\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Variation and jumps of local Gowers averages on nested sets},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\conj}{\mathcal C}

\newcommand{\V}{\mathcal V}

\newcommand{\J}{\mathcal J}
\newcommand{\Pp}{\mathcal P}
\newcommand{\F}{\mathbf f}

\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\begin{document}
\begin{center}
{\LARGE\bfseries Variation and jumps of local Gowers averages\\[3pt]
on nested sets\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let a finite interval grow around an integer. How often can the
Gowers average on the interval change by a prescribed amount?
We prove pointwise variation bounds for every variation exponent
greater than two and a jump bound with exponent two. Each point
can choose the entire chain. For cubes of dimension $r$ the
estimates hold with different functions at the vertices and
each input exponent greater than $2^r/(r+1)$. At the critical
exponent we prove weak bounds for intervals and for sets with
a uniform bound on the volume close to the boundary. Bounds on symmetric differences under translations
alone may fail to give this endpoint. Variation at exponent two fails even for one nonnegative
function on dyadic intervals. A Gaussian comparison on real
centres gives a submartingale on a reversed random walk and
controls the removal of the Gaussian weights both in Euclidean
space and on the lattice.
We also bound the variation at all large scales by one local
moment at a shorter length and apply the estimate to sequences
of signs with vanishing correlations.
\end{abstract}

\section{How often can a cube average change?}\label{intro}
For a nonempty integer interval $J$ consider
\[
  \frac1{|\Pp(J)|}
    \sum_{(a,h,k)\in\Pp(J)}
       f(a)\overline{f(a+h)f(a+k)}f(a+h+k),
\]
where $\Pp(J)$ consists of the triples $(a,h,k)\in\Z^3$
with $a,a+h,a+k,a+h+k\in J$.
This is $\|f\|_{U^2(J)}^4$. The average includes the starting point
$a$ and both increments. It assigns the same mass to every labelled
parallelogram in $J$, including the degenerate ones.

Fix an integer $x$. Pick a nested chain of intervals containing $x$,
possibly by looking at all the values of $f$. Count the times the
average changes by more than $\lambda$. Theorem~\ref{main} gives
a bound for the sum over $x$ of the largest such count at each
point. For $f$ bounded by one and supported on $N$ integers, this
sum is $O(N/\lambda^2)$. There is also a bound for variations,
which measures changes of different sizes in a single chain.

\subsection{The averages}
Fix integers $d,r\ge1$. Let $G$ be $\Z^d$ with counting measure
or $\R^d$ with Lebesgue measure. Integrals will denote either
sums or integrals accordingly. Put $\Omega=\{0,1\}^r$, $m=2^r$.
On $G^{r+1}$ write
\[
 y=(a,h_1,\ldots,h_r),\qquad v_\omega(y)=a+\sum_{i=1}^r\omega_i h_i .
\]
For a bounded measurable set $J\subset G$ of positive measure put
\[
 \Pp(J)=\{y:v_\omega(y)\in J\text{ for all }\omega\},\qquad
 A_J(\F)=\frac{1}{|\Pp(J)|}\int_{\Pp(J)}
                   \prod_{\omega\in\Omega}f_\omega(v_\omega(y))\,dy .
\]
For one function $f$ the choice $f_\omega=\conj^{|\omega|}f$,
where $\conj$ denotes conjugation, gives the local Gowers moment.
Here $|\omega|$ is the sum of the bits. We use $V(f;J)$ for this
special case. We will prove the estimates first for such repeated
inputs, with a finite auxiliary coordinate.

We specify the sets allowed near each point. Use the maximum norm
in the following geometric conditions. Let $B\ge2d$, $0<\alpha\le1$,
and put $L(J)=|J|^{1/d}$. Write $J\in\J(x)$ if
\begin{align}
  \diam J\le B L(J),\qquad &\dist(x,J)\le B L(J), \notag\\
  |J\mathbin\triangle (J+u)|
    &\le B |J| \left(\frac{|u|}{L(J)}\right)^\alpha
                  \qquad (u\in G). \label{sets}
\end{align}
In particular all axis-parallel cubes containing $x$ are allowed,
using equal numbers of points on each side on the lattice.
Intervals within one length of $x$ are allowed for $d=1$.
One can use different shapes at different scales.

A chain at $x$ is a finite list $J_0\subseteq\cdots\subseteq J_N$
in $\J(x)$. Put
\begin{align*}
 \V_q(A)(x)&=\sup_{\text{chains at }x}
   \left(\sum_{i=1}^N |A_{J_i}(\F)-A_{J_{i-1}}(\F)|^q\right)^{1/q},\\
 N_\lambda(A)(x)&=\sup_{\text{chains at }x}
   \#\{1\le i\le N: |A_{J_i}(\F)-A_{J_{i-1}}(\F)|>\lambda\}.
\end{align*}
The jump count allows small changes between the jumps being
counted. Define two critical exponents
\[
  \beta=\frac1{r+1},\qquad a_*=m\beta=\frac{2^r}{r+1}.
\]

\begin{thm}\label{main}
Let $a_*<p_\omega\le\infty$ for all $\omega$ and
$1/p=\sum_\omega 1/p_\omega>0$. Let $f_\omega\in L^{p_\omega}(G)$.
For $2<q<\infty$,
\begin{equation}\label{main-e}
 \|\V_q(A)\|_{L^p(G)}
  +\sup_{\lambda>0}\lambda \|N_\lambda(A)^{1/2}\|_{L^p(G)}
   \ll\prod_\omega\|f_\omega\|_{L^{p_\omega}(G)}.
\end{equation}
The constants may depend on $d,r,B,\alpha$ and the exponents,
with the jump bound independent of $q$.
For every $r$ the variation assertion fails at $q=2$ on $\Z$,
even in weak $L^p$ for $V(f;J)$ with $0\le f\le1$, using only
nested dyadic intervals containing the point.
\end{thm}

The threshold in the jump inequality is fixed before the $L^p$
norm. The variation uses a chain chosen pointwise.
An empty supremum of nonnegative quantities is taken to be zero. We use the
usual integral formula for $L^p$ also when $p<1$.

For equal exponents $p_\omega=mp$, the full strong range for
\eqref{main-e} is thus $p>\beta$, $p<\infty$. Indeed, take
$f=\ind_{\{0\}}$ on $\Z$ and use the chain from $\{x\}$ to
$[0,x]$ at each positive integer $x$. Its change is comparable
to $(1+x)^{-(r+1)}$ by \eqref{volume} below. This rules out
strong variation at and below $p=\beta$. We will give a weak
estimate at equality for intervals. We do not claim a full range
for unequal exponents.

In the Euclidean case averages at $x$ can be indexed by translates
$x+J'$ of the sets allowed at zero. For each fixed $J'$ the
average is continuous in $x$ by translation continuity in
$L^{a_*}$ on bounded regions and \eqref{bases} below.
In particular the suprema are measurable, since the jump
threshold is strict.

\subsection{What happens within a factor of two}
Write $\mathcal I=\Z$ in the continuous case and
$\mathcal I=\{0,1,\ldots\}$ on the lattice. For $j\in\mathcal I$
let
\[
 \J_j(x)=\{J\in\J(x):2^j\le L(J)<2^{j+1}\}.
\]
Write $\V_{2,j}$ for the variation over chains restricted to
$\J_j(x)$ and let
\[
 D_j(A)(x)=\sup_{J,J'\in\J_j(x)}|A_J(\F)-A_{J'}(\F)|.
\]
The two sets in this last definition need not be nested.

\begin{thm}\label{short}
With the hypotheses of Theorem~\ref{main},
\begin{equation}\label{short-e}
 \left\|\left(\sum_{j\in\mathcal I}
          \big(\V_{2,j}(A)^2+D_j(A)^2\big)\right)^{1/2}\right\|_{L^p(G)}
       \ll \prod_\omega\|f_\omega\|_{L^{p_\omega}(G)}.
\end{equation}
\end{thm}

For example, after a shift of the starting point by up to the
length of an interval, the two local Gowers moments have a
difference bounded by this same-scale oscillation. The theorem
controls the sum of the squares over all dyadic scales. In
particular, the obstruction at exponent two in
Theorem~\ref{main} comes from comparisons between widely
separated lengths.

\subsection{The critical input exponent}
One can allow $p_\omega=a_*$ in weak bounds if neighbourhoods
of the boundary have controlled volume. For $u>0$ put
\[
  \partial_u J=\{z\in G:\dist(z,J)\le u,\
                     \dist(z,G\setminus J)\le u\}.
\]
Fix a further parameter $B_\partial$ and, for the next theorem,
restrict $\J(x)$ to sets also satisfying
\begin{equation}\label{boundary}
      |\partial_u J|\le B_\partial |J|(u/L(J))^\alpha
              \quad (0<u\le L(J),\ \ u\ge1\text{ on the lattice}).
\end{equation}
This holds for intervals and axis-parallel cubes with
$\alpha=1$ and a constant depending only on $d$.

\begin{thm}\label{weak}
Assume \eqref{boundary}. Let $a_*\le p_\omega\le\infty$ and
$1/p=\sum_\omega 1/p_\omega>0$. Then \eqref{main-e} and
\eqref{short-e} hold with the output $L^p$ norms replaced by
$L^{p,\infty}$, with constants also depending on $B_\partial$.
When $d=\alpha=1$ the same conclusion holds under
\eqref{sets} alone, with constants independent of $B_\partial$.
If $d>\alpha$, the weak estimates at $p_\omega=a_*$ fail for
the full class \eqref{sets} with $B=8d$, in both groups. This failure
applies separately to the jump bound, the variation bound for
each finite $q>2$, and the square function of the short variations.
\end{thm}

Here $\|u\|_{p,\infty}=\sup_{\tau>0}\tau|\{|u|>\tau\}|^{1/p}$.
The condition $d>\alpha$ includes $d=1$ for every $\alpha<1$.
In the counterexample the freedom to remove many isolated points
has little effect on translations of the sets but a large effect
on the cube average.

\begin{cor}\label{erg}
Let $(T^u)_{u\in\Z^d}$ be a measure-preserving action on a
probability space $(X,\mu)$. In $A_J$ replace each
$f_\omega(v_\omega(y))$ by $f_\omega(T^{v_\omega(y)}x)$, with
$f_\omega\in L^{p_\omega}(X)$. Use sets in $\J(0)$. The strong
and weak estimates above hold on $X$ under their respective
hypotheses. For almost every $x$ the averages have a common
limit as $L(J)\to\infty$ over the corresponding family of sets.
\end{cor}

\begin{proof}[Deduction from the estimates]
Restrict first to sets with $L(J)\le R$. For fixed $x$, take the
functions $u\mapsto f_\omega(T^u x)$ on $[-M,M]^d$ and zero
elsewhere. Apply the estimates on the lattice and keep the points
at distance greater than $2BR$ from the boundary. All allowed sets
there, after subtracting their point of observation, range over
the prescribed family at zero. Raise
the estimates to the power $p$ and integrate in $x$, keeping
one fixed level in a weak estimate. H\"older with exponents
$p_\omega/p$ and invariance bound the integrated right side by
the volume of the large box times a constant times
$\prod_\omega\|f_\omega\|_{p_\omega}^p$. Factors with infinite
exponent use the essential supremum.
Divide by the interior volume and send $M$ and then $R$ to
infinity, working with each fixed jump threshold. Enlarge
$B_\partial$ to include cubes when necessary. For the limit
use the nested cubes $\{0,\ldots,2^j-1\}^d$. Finite $q$-variation
gives convergence along this sequence. The short estimate implies
$D_j(A)(x)\to0$ almost surely, which includes every other choice.
\end{proof}

\subsection{How much variation remains at large scales?}
Assume here that $G=\Z^d$ and $H,T$ are integers with $1\le T\le H$.
We use \eqref{sets} alone. For any restriction $\mathcal R$ on
the lengths, let
\[
  \mathcal L_{\lambda,\mathcal R}(A)=
     \sup_J |A_J|+\V_q(A)+\lambda N_\lambda(A)^{1/2}
       +\left(\sum_j(\V_{2,j}(A)^2+D_j(A)^2)\right)^{1/2},
\]
where \emph{every} term uses only the allowed lengths. Write
$\mathcal R=[H,\infty)$ when $L(J)\ge H$. For one input put
$V_T(f;u)=V(f;u+\{0,\ldots,T-1\}^d)$.

\begin{thm}\label{tail}
For $q>2$ and $f_\omega\in L^{2m}(\Z^d)$,
\begin{equation}\label{tail-e}
 \sup_{\lambda>0}\|\mathcal L_{\lambda,[H,\infty)}(A)\|_2
    \ll \prod_\omega
       \left(\|V_T(f_\omega;\cdot)\|_2+
          (T/H)^{\alpha/2}\|f_\omega\|_{2m}^m\right)^{1/m}.
\end{equation}
\end{thm}

Thus one short length suffices to control the jumps and variation
on \emph{all} the larger sets. For bounded diagonal inputs on
integer intervals, \cite[Proposition 2.2]{Max} bounds the
mean square oscillation on intermediate lengths by a difference of
moments and two boundary errors. This can be small even when
both moments are large.
The next application illustrates the use of keeping the inputs
separate in \eqref{tail-e}.

Take $d=1$ and a sequence of signs $a(n)$ on the positive integers,
extended by zero elsewhere. Suppose
\begin{equation}\label{signs}
   \lim_{X\to\infty}\frac1X\sum_{n=1}^X\prod_{h\in S}a(n+h)=0
  \quad\text{for all finite }S\subset\Z_{\ge0}
       \text{ with }0<|S|\le 2m\text{ even}.
\end{equation}
All shifts in this assumption are fixed before taking the limit.

\begin{thm}\label{signapp}
Fix $C\ge1$ and $2<q<\infty$. Prescribe $s$ of the $m$ inputs to
be $a$, $1\le s\le m$, and let the others be arbitrary functions
bounded in modulus by one. Under \eqref{signs}, for every integer
$H\ge1$,
\begin{equation}\label{sign-e}
 \limsup_{X\to\infty}
    \sup_{\mathrm{free\ inputs}}\ \sup_{\lambda>0}
    \frac1X\sum_{x=1}^X\mathcal L_{\lambda,[H,CX]}(A)(x)^2
            \ll_{r,q,B,\alpha,C} H^{-\alpha s/m}.
\end{equation}
\end{thm}

The free inputs may depend on $X$ and are fixed before the
sum over $x$. The sets and chains may depend on $x$ and on all
the inputs. In particular for intervals and $s=m$ the right
side is $O(1/H)$ with $\alpha=1$. For any $H(X)\to\infty$ the
corresponding finite average tends to zero, by first comparing
with a fixed $H$. This last assertion gives no rate in $X$.

For the Liouville function, \eqref{signs} is a finite list of
orders of the ordinary Chowla conjecture. Vojdanovski
\cite[Theorem 1 and Appendix A]{VV} gives an argument for all
orders using Dirichlet GRH, together with a Lean development
taking GRH as a hypothesis. His Theorem A.1 gives local uniformity
for a common length $H(X)\le X$ tending to infinity. Its
nilsequence estimate also allows the choice of subintervals,
with normalisation by that common length.
Theorem~\ref{signapp} is
an implication from \eqref{signs}, with pointwise choice of
lengths, shapes and chains. No assertion concerning the status
of GRH or the verification of that development is needed for
this implication. Section~\ref{law} also gives a limiting
distribution for the variation when all even orders are available.

\subsection{Comparison and method}
Variation inequalities for martingales go back to
L\'epingle \cite{Lepingle}. Pisier and Xu \cite{PX} studied
strong variation for martingales and orthogonal series.
For the
separation into short variation and dyadic jumps see Jones,
Seeger and Wright \cite[Lemma 1.3]{JSW}. In the linear case,
Krause and Zorin-Kranich \cite[Theorem 1.4]{KZK} prove weighted
bounds for a square function with a separate spatial supremum
at each scale. De Fran\c ca Silva and Zorin-Kranich
\cite[Lemma 3.2]{FSZK} give uncentred variation estimates for
ball averages, including weak type $(1,1)$.

For $r=1$, the variables $a$ and $a+h$ range independently over
$J$. Thus $A_J$ is a product of two ordinary averages.
Ding, Hong and Wu \cite[Theorem 1.1]{DHW} prove variation bounds
including weak endpoints along dilates of a convex body in the
space of two independent variables, which includes products of
identical convex bodies. Do, Oberlin and Palsson
\cite[Theorems 1.1 and 1.2]{DOP} study variations of bilinear
averages with a common shift parameter. For $r\ge2$ the $m$
vertices here depend on only $r+1$ variables, and in general
their average does not factor.

The geometry in the present question is relevant to the comparison
with cubic ergodic averages. For example, the averages of
Chu and Frantzikinakis \cite[Theorem 1.1]{CF} and
Durcik and \v Skreb \cite[Theorem 1.1]{DS} have a fixed origin
and average the increments in a box. The former authors prove
almost everywhere convergence in a setting allowing non-commuting
transformations. The latter prove a norm-variation inequality for
commuting transformations, summing powers of $L^p$ norms along
a common list of cutoffs.
For norm-variation of multiple ergodic averages with one common
iteration index see also van Doorn, Durcik, Roos, Slav\'ikov\'a
and Thiele \cite[Theorem 1.2]{vDDRST}.
Here all vertices are in a single set,
the origin is one of the variables of integration, and the chain
can depend on the point. Our estimates use this additional average
over the origin in an essential way.

The proof has two steps where the exponent $\beta$ matters.
A cube integral with no normalisation has a simple bound at
the critical input exponent $a_*$. Under a Gaussian weight,
the vertex maps also satisfy a geometric Brascamp--Lieb inequality.
Together with Gowers--Cauchy--Schwarz it gives a one-sided comparison
between two scales for the power $\beta$ of the local moment.
The comparison has constant one even for integer data, as we let
the centre and the smoothing variables take real values.

In Sections~\ref{gaussian} and \ref{sharp} we sum losses in this
comparison to remove Gaussian weights uniformly over shapes.
At the critical exponent, input mass can concentrate arbitrarily
near the boundary. Section~\ref{exceptional} groups all the fine
resolutions belonging to a single exceptional region before
estimating their total effect. This is where \eqref{boundary}
enters. In Section~\ref{prob} the Gaussian comparison along a
reversed random walk gives a submartingale. Clipping its values
at a fixed height allows a single stopping argument for both
the interior and the critical exponent. Section~\ref{sparse}
derives a sparse bound and the stated range of exponents.
Sections~\ref{tails} and \ref{law} use the first terms of the
telescoping sums to estimate the variation at large scales.
Section~\ref{end} gives the two counterexamples.

The single-function inequality is the main step. We first explain
why this suffices even for unrelated functions at the vertices.

\section{Separating the vertices by a finite group}\label{polar}
Fix
\begin{equation}\label{balanced}
 \beta\le p_0<2\beta,\qquad c=mp_0,\qquad
 \kappa=p_0/\beta\in[1,2).
\end{equation}
Require \eqref{boundary} when $p_0=\beta$. Until
Section~\ref{sparse} we seek the \emph{weak} estimates with
$p=p_0$, $p_\omega=c$. Let $E=(\Z/3\Z)^r$ with its uniform probability measure. Embed
$\Omega$ in $E$ by taking the bits modulo three. Write
$\eta=(b,k_1,\ldots,k_r)\in E^{r+1}$ and define $v_\omega(\eta)$
as for $G$. For $g\in L^c(G\times E)$ consider
\begin{equation}\label{tagged}
 W(g;J)=\frac{1}{|\Pp(J)|}\int_{\Pp(J)}
   \E_{\eta\in E^{r+1}}\prod_\omega\conj^{|\omega|}
         g(v_\omega(y),v_\omega(\eta))\,dy .
\end{equation}
The finite coordinate is averaged freely. We use both the variation
and jump notation above for this family as well.

\begin{lem}\label{reduction}
It suffices to prove the weak versions of \eqref{main-e} and
\eqref{short-e} for \eqref{tagged} with right side $C\|g\|_c^m$.
\end{lem}
\begin{proof}
Suppose every input has $L^c$ norm one, by multilinearity.
For each $\omega$ take an independent uniform cube root of unity
$z_\omega$. On $G\times E$ put
\[
  g_z(u,b)=
   \begin{cases}
     z_b\conj^{|b|}f_b(u),&b\in\Omega,\\
     0,&b\notin\Omega.
   \end{cases}
\]
Its $L^c$ norm is at most one. Define
$\chi(z)=\prod_{\omega}z_\omega^{(-1)^{|\omega|}}$. We claim
\begin{equation}\label{extract}
 \E_z\overline{\chi(z)} W(g_z;J)
   =\frac{2^{r-1}r!}{|E|^{r+1}} A_J(\F).
\end{equation}
Indeed, for a nonzero contribution every binary label has to
occur, since its prescribed exponent is nonzero modulo three.
There are exactly $m$ positions, so each occurs once and at the
prescribed parity. Thus the affine map
$\omega\mapsto b+\sum_i\omega_i k_i$ is a bijection of the binary
cube onto itself preserving parity. A coordinate depending on
two inputs with nonzero coefficients would take all three values
by varying just those inputs. Each coordinate therefore uses
one bit, giving that bit or its complement, and the bits used
must be distinct. Precisely $2^{r-1}r!$ of these permutations
and complementations preserve parity. Each determines a unique
$\eta$. These symmetries act by measure-preserving changes of
variables on $\Pp(J)$, by reordering the increments and replacing
$a,h_i$ by $a+h_i,-h_i$ for a complemented bit. Parity ensures
cancellation of the two conjugations. This proves \eqref{extract}.

For either variation, or for $D_j$, use the triangle inequality.
For the jump bound, if a fixed finite linear combination changes
by more than $\lambda$, one of the terms changes by more than
$\lambda$ divided by the sum of absolute coefficients. Sum the
counts and use that the number of terms is bounded in terms of
$r$. The weak bounds are preserved under these finite sums by
a union bound with a fixed change of threshold.
This proves the lemma.
\end{proof}

We record an absolute convergence bound. For functions $u_\omega$
on $G\times E$, using all $r+1$ variables on this group,
\begin{equation}\label{bases}
  \int\prod_\omega |u_\omega(v_\omega(y))|\,dy
              \le\prod_\omega\|u_\omega\|_{a_*}.
\end{equation}
For each vertex take the basis of that vertex and its $r$
neighbours in the cube. Its projections are independent coordinates
for product Haar measure, by a change of variables with integer
inverse and determinant of modulus one. Each vertex occurs in
$r+1$ bases. Write the integrand as the geometric mean over
the $m$ bases of the products of $|u_\omega|^{a_*}$ on those
bases, then apply H\"older. The same proof works without $E$.
For the critical exponent of the Gowers norm see also
Eisner and Tao \cite[(5)--(6)]{ET}.

On $G\times E$, the integral of a cube product with one function
and the indicated conjugations is nonnegative. The modulus of
the integral with different inputs at its vertices is bounded
by the product of the $m$th roots of the corresponding diagonal
integrals. These are the usual cube positivity and
Gowers--Cauchy--Schwarz inequalities. For completeness, with
all increments but the last fixed, integrate the two opposite
faces using independent origins $a$ and $a+h_r$, including
their finite components. For identical inputs this gives an
absolute square. In general Cauchy--Schwarz in the remaining
increments bounds the modulus by the geometric mean of the
integrals obtained by copying one face onto the opposite face
in both possible ways with the prescribed conjugations.
Repeat in all directions. These arguments apply first with
bounded inputs of bounded support, and extend by approximation
whenever the absolute integrals converge. We will apply them
after multiplying the inputs by indicators or Gaussians.
The bound \eqref{bases} ensures absolute convergence in both cases.

For $J$ as in \eqref{sets} we have, with $D=d(r+1)$,
\begin{equation}\label{volume}
  |\Pp(J)|\asymp_{d,r,B} L(J)^D .
\end{equation}
The upper bound follows from the origin and singleton vertices.
For the lower bound successively use the identity
\[
 \int\int u(z)u(z+h)\,dz\,dh=\left(\int u\right)^2
\]
for the product $u$ on a face with its earlier increments fixed
and input $\ind_J$. At the step from $k-1$ to $k$ increments the
integral is at least the square of the preceding integral divided
by $C L(J)^{d(k-1)}$, by Cauchy--Schwarz on the possible
$k-1$ increments. This gives \eqref{volume} by induction.
The marginal density of any vertex is $O(L(J)^{-d})$ on $J$
by the same upper count. Hence the mixed averages are defined
for the stated inputs.

\section{A comparison with constant one}\label{gaussian}
Fix $g\in L^c(G\times E)$. Implicit constants in the next four
sections may depend on $d,r,B,\alpha,p_0$ and, when needed,
$B_\partial$ and $q$.
Use Euclidean norms in Gaussian weights.

\subsection{Real centres for both groups}
Write $e(x)=(x,0,\ldots,0)$ and
\[
  Q(y)=\frac1m\sum_{\omega\in\Omega}|v_\omega(y)|^2
      =\left|a+\frac12\sum_{i=1}^r h_i\right|^2
                      +\frac14\sum_{i=1}^r|h_i|^2 .
\]
Let $\gamma_t$ be the probability density on $\R^D$ proportional
to $\exp(-Q(y)/(2t^2))$ and $\nu_t$ the density of any of its
vertices. Thus $\nu_t$ is the centred Gaussian on $\R^d$ with
covariance $(r+1)t^2 I_d$. In these definitions the variables
are real also for the lattice problem.

Put
\[
 F(w)=\operatorname{Re}\E_{\eta\in E^{r+1}}\prod_\omega
    \conj^{|\omega|}g(v_\omega(w),v_\omega(\eta)),
 \qquad w\in G^{r+1}.
\]
For $x\in\R^d$ let $F_x$ be the signed measure on $\R^D$ obtained
by translating $F(w)\,dw$ by $-e(x)$, where $dw$ denotes Haar
measure on $G^{r+1}$. On the lattice this gives a measure with
atoms at the points $w-e(x)$. Define
\[
  Y_t(x,y)=(\gamma_t*F_x)(y),\qquad W_t(x)=Y_t(x,0).
\]
The real part does not change $W_t$ or the sharp average
\eqref{tagged}, by cube positivity. Indeed the weight in $W_t$
is a positive normalising constant times the product of the
weights $\exp(-|v_\omega(w)-x|^2/(2mt^2))$. For $Y_t$ use instead
the centres $x+v_\omega(y)$ at the vertices. All normalising
constants agree, so Gowers--Cauchy--Schwarz gives
\begin{equation}\label{gcs}
    W_t(x)\ge0,\qquad
    |Y_t(x,y)|\le \prod_\omega W_t(x+v_\omega(y))^{1/m}.
\end{equation}
The weighted integrals converge by \eqref{bases}.
For $s,t>0$ and $S^2=s^2+t^2$ we have exactly
\begin{equation}\label{compose}
       \int_{\R^D}Y_t(x,y)\gamma_s(y)\,dy=W_S(x)
\end{equation}
by Gaussian convolution. No lattice approximation occurs here.

\subsection{The vertex directions}
The following instance of the Gaussian Brascamp--Lieb inequality
is also a case of Chen, Dafnis and Paouris
\cite[Theorem 1(i)]{CDP}. We include the calculation by the
semigroup method of their Section 2.2 to exhibit the exponent.
For any nonnegative $u_\omega$ on $\R^d$,
\begin{equation}\label{GBL}
   \int \prod_\omega u_\omega(v_\omega(y))^{1/a_*}\gamma_s(y)\,dy
          \le\prod_\omega\left(\int u_\omega(z)\nu_s(z)\,dz\right)^{1/a_*}.
\end{equation}
Indeed, use the standard Gaussian variable
$z=(a+\sum_i h_i/2,h_1/2,\ldots,h_r/2)/s$.
The maps $B_\omega z=v_\omega(y)/(s\sqrt{r+1})$ have block rows
\[
        \frac{(1,2\omega_1-1,\ldots,2\omega_r-1)}{\sqrt{r+1}}
                   \otimes I_d .
\]
Consequently $B_\omega B_\omega^*=I_d$ and
$\sum_\omega a_*^{-1}B_\omega^*B_\omega=I_D$.
For standard Gaussian measure let
$P_l u(z)=\E u(e^{-l}z+\sqrt{1-e^{-2l}}\,Z)$ with $Z$ standard
Gaussian. Absorb the factor $s\sqrt{r+1}$ into the functions.
First suppose they are smooth with bounded derivatives, bounded
above and bounded away from zero. Differentiate the integral of
$H_l(z)=\prod_\omega(P_l u_\omega)(B_\omega z)^{1/a_*}$.
Writing $b_\omega=\nabla\log(P_lu_\omega)(B_\omega z)$,
the derivative is the integral of
\[
   H_l\left(\sum_\omega a_*^{-1}|b_\omega|^2
      -\left|\sum_\omega a_*^{-1}B_\omega^* b_\omega\right|^2\right).
\]
In fact the generator $\Delta-z\cdot\nabla$ commutes with the
projections and has integral zero, so the formula follows from
the product rule. The bracket is nonnegative by the second matrix
identity. Let $l\to\infty$ to obtain \eqref{GBL}. Approximation
in Gaussian $L^1$, passage to an almost everywhere convergent
subsequence and Fatou's lemma give the general case.

Write $\E_s$ for integration against $\gamma_s$ in $y$ and
$P_s' u(x)=\int u(x+z)\nu_s(z)\,dz$. By \eqref{gcs} and
\eqref{GBL}, for every $\rho>0$,
\begin{equation}\label{maincomp}
  \E_s |Y_t(x,y)|^{\rho/\beta}
          \le (P_s' W_t^\rho(x))^{1/\beta}.
\end{equation}
At $\rho=\beta$, \eqref{compose} therefore gives
\begin{equation}\label{oneway}
               W_S(x)^\beta\le P_s' W_t^\beta(x).
\end{equation}
We use \eqref{oneway} both to define a submartingale and
to control the error of the comparison.

\subsection{The good centres}
For $u\in G$ put $\mu(u)=\E_{b\in E}|g(u,b)|^c$. On the lattice
extend $\mu$ to $\R^d$ by constants on the cells
$u+[-1/2,1/2)^d$. Thus $I=\int_{\R^d}\mu=\|g\|_c^c$ in both
problems. Take $t>0$ in the Euclidean case and $t\ge1$ on the
lattice. With $U_t=W_t^\beta$ and a fixed constant $C_1>0$,
\begin{equation}\label{gaussmaj}
 U_t(x)^\kappa=W_t(x)^{p_0}
       \ll P_{C_1t}'\mu(x),\qquad \int_{\R^d}U_t^\kappa\ll I .
\end{equation}
Indeed, \eqref{bases} first gives
\[
 U_t(x)\ll t^{-d}\int_G e^{-c_1|u-x|^2/t^2}
                      \E_{b\in E}|g(u,b)|^{a_*}\,du .
\]
On the lattice the sum is bounded by the analogous integral of
the step function with a reduced Gaussian decay constant, since
$t\ge1$. Jensen now gives \eqref{gaussmaj} as $a_*\kappa=c$.

Let $\mathcal M$ denote the uncentred Hardy--Littlewood maximal
operator over axis-parallel cubes. Use a dyadic grid in $\R^d$,
starting with the above unit cells and their dyadic ancestors
on the lattice. Let $\mathcal B$ be the disjoint maximal dyadic
cubes $P$ with average of $\mu$ greater than one. In the lattice
case we use no cubes smaller than a unit cell. For a sufficiently
large fixed $\Lambda$ define
\[
 \mathcal G=\{x:\mathcal M\mu(x)\le 1\}
              \setminus\bigcup_{P\in\mathcal B}\Lambda P .
\]
Dilations of a cube have its centre fixed. The weak maximal
inequality and $\sum_P|P|\le I$ give $|\R^d\setminus\mathcal G|\ll I$.
By \eqref{gaussmaj}, for $x\in\mathcal G$,
\begin{equation}\label{max}
         W_t(x)\le K,\qquad P_s' U_t^\kappa(x)\ll1\quad (s>0)
\end{equation}
with a fixed $K$, since every centred Gaussian average of $\mu$
is bounded by a constant times $\mathcal M\mu$.

\subsection{A summable deficit}
Take a large positive integer $b$ depending on $d,r,B$. For
$j\in\mathcal I$ and an integer $h\ge0$ set
\begin{equation}\label{sizes}
 H=2^j,\quad S=2^b H,\quad t=2^{-h}H,\quad
 s=\sqrt{S^2-t^2},\quad Z_j(x)=W_S(x).
\end{equation}
Use only $j\ge h$ on the lattice. Define
\begin{equation}\label{def}
 \phi(u)=
 \begin{cases}
       u^\kappa,&1<\kappa<2,\\
       u^2/(1+u),&\kappa=1
 \end{cases}
 \quad (u\ge0),\qquad
 \Delta_{j,h}=P_s'\phi(U_t)-\phi(U_S).
\end{equation}
The function $\phi$ is increasing and convex, with
$0\le\phi(u)\le u^\kappa$. By \eqref{oneway}, Jensen and translation
invariance,
\begin{equation}\label{tele}
 \Delta_{j,h}\ge0,\qquad
 \sum_j\int_{\R^d}\Delta_{j,h}\ll (b+h) I .
\end{equation}
On a finite range the integrals telescope with gap $b+h$ and
\eqref{gaussmaj} bounds the initial terms.

For $u,v\ge0$ write $D_\phi(u,v)=
\phi(u)-\phi(v)-\phi'(v)(u-v)$. For $1<\kappa<2$ we have also for
real $u$ and $v\ge0$,
\begin{equation}\label{convex}
 |u|^\kappa-v^\kappa-\kappa v^{\kappa-1}(u-v)
       \gg \frac{|u-v|^2}{(|u|+v)^{2-\kappa}} .
\end{equation}
Use zero at $(0,0)$. This follows by homogeneity, strict convexity
and Taylor expansion at $u=v>0$. At $\kappa=1$ the useful identity is
\begin{equation}\label{atcrit}
       D_\phi(u,v)=\frac{(u-v)^2}{(1+u)(1+v)^2}
       =(1+u)\left(\frac{u}{1+u}-\frac{v}{1+v}\right)^2 .
\end{equation}
For $u,v\ge0$, both formulas imply
\begin{equation}\label{clip}
 |\zeta(u)-\zeta(v)|^2\ll_K D_\phi(u,v),
     \qquad \zeta(u)=\min(K,u^{1/\beta}).
\end{equation}
For $\kappa=1$ this follows directly from \eqref{atcrit}, since
$z\mapsto\min(K,(z/(1-z))^{1/\beta})$ is Lipschitz on $[0,1)$.
For $\kappa>1$ use \eqref{convex} and the Lipschitz bound for
$\zeta$ on bounded intervals. If the larger argument exceeds
$2(1+K^\beta)$ while the smaller is at most $K^\beta$, the
right side is bounded below by a positive constant. In the
remaining unbounded case the left side vanishes.
Therefore
\begin{equation}\label{sq2}
   P_s'\big(|\zeta(U_t)-\zeta(U_S(x))|^2\big)(x)
                         \ll \Delta_{j,h}(x)
\end{equation}
for every $x$, since the integrated linear term is nonnegative by
\eqref{oneway}.

\subsection{The smoothed product}
\begin{lem}\label{deficit}
Let $x\in\mathcal G$. Suppose a finite list of weights on $\R^D$
satisfies $\sum_i|a_i|\le C\gamma_s$, $\max_i\|a_i\|_1\le C\delta$
with $0<\delta\le1$. When $\kappa=1$, suppose in addition that
on their supports
\begin{equation}\label{low}
              U_t(x+v_\omega(y))\le C\quad(\omega\in\Omega).
\end{equation}
Then for some $\eta>0$ depending only on $\kappa$,
\begin{equation}\label{sq1}
 \sum_i\left|\int a_i(y)(Y_t(x,y)-Z_j(x))\,dy\right|^2
       \ll_C \delta^\eta \Delta_{j,h}(x).
\end{equation}
\end{lem}
\begin{proof}
Abbreviate $Y=Y_t(x,\cdot)$, $Z=Z_j(x)$ and
$T=(P_s' U_t^\kappa(x))^{1/p_0}$. We have $\E_s Y=Z$ and
$\E_s |Y|^\kappa\le T^\kappa$ by \eqref{compose} and
\eqref{maincomp} at $\rho=p_0$. Also $Z\le T\ll1$ by \eqref{max}.

First let $\kappa>1$. By \eqref{convex},
\[
  \E_s\frac{|Y-Z|^2}{(|Y|+Z)^{2-\kappa}}
       \ll T^\kappa-Z^\kappa \ll T^{p_0}-Z^{p_0}
       =\Delta_{j,h}(x).
\]
Cauchy--Schwarz in each integral of \eqref{sq1} gives the product
of the integral of the quotient against $|a_i|$ and
\[
  \int |a_i|(|Y|+Z)^{2-\kappa}
      \ll_C \delta^{1-(2-\kappa)/\kappa}
\]
by H\"older. Summing and using $\sum_i|a_i|\le C\gamma_s$ gives
the bound.

For $\kappa=1$ put $A=\prod_\omega W_t(x+v_\omega(y))^{1/m}$.
By \eqref{gcs} and \eqref{GBL}, $|Y|\le A$ and $\E_s A\le T$.
On the set $L$ where \eqref{low} holds, $|Y-A|^2\ll_C A-Y$.
It follows that
\[
 \E_s\ind_L |Y-A|^2
     \ll_C T-Z\ll \phi(T^\beta)-\phi(Z^\beta)
                         \le\Delta_{j,h}(x).
\]
The middle inequality holds because on a bounded interval the
derivative of $u^{1/\beta}$ is at most a constant times $\phi'(u)$,
as $1/\beta=r+1\ge2$. The last step is Jensen. Moreover on $L$,
$A$ lies between the smallest and largest vertex values of $W_t$,
so
\[
 \ind_L |A-Z|^2\ll_C \sum_\omega
         D_\phi\big(U_t(x+v_\omega(y)),U_S(x)\big)
\]
by \eqref{atcrit} on bounded intervals. Integrate and use the
common marginal and \eqref{oneway}. We have obtained
$\E_s\ind_L |Y-Z|^2\ll_C\Delta_{j,h}(x)$. Cauchy--Schwarz with
each weight followed by summation proves \eqref{sq1} with $\eta=1$.
\end{proof}

\section{Removing the Gaussian weights}\label{sharp}
For real $x$ put $\pi x=x$ in the Euclidean problem, and take
$\pi x$ to be the lattice point whose unit cell contains $x$ in
the discrete problem. Cells are half-open. We will prove
\begin{equation}\label{close}
 \sum_{j\in\mathcal I}\int_{\mathcal G}
  \Big(\sup_{J\in\J_j(\pi x)}|W(g;J)-Z_j(x)|^2+
       \V_{2,j}(W(g;\cdot))(\pi x)^2\Big)\,dx\ll I .
\end{equation}
The reference $Z_j$ may vary inside a cell. Any function of
$\pi x$ alone has the same distribution in real $x$ as the
original function on $G$.

\subsection{Kernels of nested sets}
Let $J\in\J_j(\pi x)$. In the Euclidean case use
$K_J(y)=|\Pp(J)|^{-1}\ind_{\Pp(J-x)}(y)$. On the lattice put
\[
  K_J(y)=|\Pp(J)|^{-1}\ind_{\Pp(J)}(w)
   \quad\text{for }y\in w-e(x)+[-1/2,1/2)^D,\quad w\in\Z^D .
\]
Then $\int_{\R^D}K_J(y)\,dy=1$ and
$\int K_J\,dF_x=W(g;J)$. Use either a single
weight $p_1=K_J$ or the list $p_i=K_{J_i}-K_{J_{i-1}}$
from a chain at this scale. In both cases
\begin{align}
 \sum_i |p_i(y)|&\le C H^{-D}\ind_{\{|y|\le C H\}}, \label{kernel}\\
 \|p_i-\tau_zp_i\|_1&\le C\min\{1,(|z|/H)^\alpha\}.
 \label{kertrans}
\end{align}
Here $\tau_zp(y)=p(y-z)$. For \eqref{kernel}, all vertices are
within $O(H)$ of $x$ and \eqref{volume} bounds the density.
For a fixed $y$, membership is increasing along the chain and the
normalisation decreases. After the first entry a point can only
lose weight, giving \eqref{kernel} also for differences.
For \eqref{kertrans}, first work on $G^{r+1}$ before extending to
cells. A point in the symmetric difference of cube
domains has at least one vertex in a symmetric difference from
\eqref{sets}, translated by $x$ and with displacement
$v_\omega(z)$. Here the displacements are in the group $G^{r+1}$. When $|z|\le H$, the remaining $r$ free vector
variables have volume $O(H^{dr})$. Divide by \eqref{volume}.

The same estimate holds for every real translation of the lattice
step functions. For a displacement along one axis of modulus
$\theta\le1$ the $L^1$ difference is $\theta$ times that for
a unit translation, by integration over the cells. Decompose a
general displacement into integer and fractional shifts along the
axes and use $0<\alpha\le1$.

For $0<\sigma\le 2H$ we deduce
\begin{align}
 \sum_i\big(|p_i(y)|+(|p_i|*\gamma_\sigma)(y)\big)
      &\le C\gamma_s(y), \label{dom}\\
 \|p_i-p_i*\gamma_\sigma\|_1&\le C(\sigma/H)^\alpha .
 \label{small}
\end{align}
For the first one use the bound $CH^{-D}$ on a ball of radius
$C'H$ and outside this ball multiply the bound by the Gaussian
tail at distance $|y|/2$. This gives
$C H^{-D}\exp(-c|y|^2/H^2)$, dominated by $C\gamma_s(y)$
for every $s=\sqrt{S^2-t^2}$ in use if $b$ is large enough.
The second estimate follows by averaging \eqref{kertrans}.

\subsection{Successively finer resolutions}
We estimate the $\ell^2$ norm over the list of
\[
       \int p_i\,dF_x-Z_j(x)\int p_i(y)\,dy .
\]
In the Euclidean case first replace $F_x$ in this display by
$Y_\epsilon(x,\cdot)\,dy$ at any dyadic $\epsilon\le H$. On
the lattice take $\epsilon=1$ and keep the last unsmoothed term
separately. Begin with $\int p_i(Y_H-Z_j)$, for which $h=0$.
To pass from resolution $2t$ to $t$ with $\epsilon\le t\le H/2$
dyadic, add
\begin{equation}\label{rest}
 \int p_i(Y_t-Y_{2t})=
 \int a_{i,t}(Y_t-Z_j),\qquad a_{i,t}=p_i-p_i*\gamma_{\sqrt3 t}.
\end{equation}
This identity uses Gaussian convolution and the zero integral of
$a_{i,t}$. By \eqref{dom} and \eqref{small} the size hypotheses
of Lemma~\ref{deficit} hold with $\delta=2^{-\alpha h}$, using
$a_{i,H}=p_i$.

For $\kappa>1$ apply that lemma immediately. For $\kappa=1$
we will apply it to a portion $\theta_t(y)a_{i,t}(y)$ where
$0\le\theta_t\le1$ and \eqref{low} holds. Section~\ref{exceptional}
will specify $\theta_t$ and handle the remaining portion.
In either case Lemma~\ref{deficit} bounds the $\ell^2$ norm of
the indicated contribution by
\[
      C 2^{-\alpha h\eta/2}\Delta_{j,h}(x)^{1/2}
\]
uniformly over the lists. Taking $\ell^2$ over $j$, then $L^2$
over good $x$, costs
$O(2^{-\alpha h\eta/2}\sqrt{(b+h) I})$ by \eqref{tele}.
The sum over $h$ converges.

In Euclidean space $Y_\epsilon$ tends to the density of $F_x$ in
local $L^1$ as $\epsilon\downarrow0$, by the approximate identity
property. Indeed this density is locally integrable by \eqref{bases}
and integrable in absolute value against every Gaussian weight.
Thus bounds uniform in $\epsilon$ by a common pointwise majorant
pass to each list. This already proves \eqref{close} there when
$\kappa>1$.

\subsection{The last lattice scale}
On the lattice the additional term is
\begin{equation}\label{lattice}
    \sum_{w\in\Z^D} a_i(w)F(w),\qquad
    a_i(w)=(p_i-p_i*\gamma_1)(w-e(x)).
\end{equation}
We have
\begin{equation}\label{atomic}
  \sum_i|a_i(w)|\ll H^{-D}e^{-c_2|w-e(x)|^2/H^2},
     \qquad \max_i\sum_w|a_i(w)|\ll H^{-\alpha}.
\end{equation}
The first bound follows from \eqref{dom}. For the second,
convolution at the cell centres averages integer translates
with the law of a rounded Gaussian of scale one. Apply
\eqref{kertrans} at those integer displacements. The discrete
sum of the differences equals the integral for the step functions.

For $\kappa>1$, Jensen in the label variables, domination by a
product of broader vertex Gaussians and \eqref{bases} give
\begin{equation}\label{atomG}
   H^{-D}\sum_w e^{-c_2|w-e(x)|^2/H^2}|F(w)|^\kappa
             \ll (P'_{C_2H}\mu(x))^{1/\beta}
\end{equation}
with $C_2$ fixed. Here $a_*\kappa=c$. The conversion to an integral
over unit cells uses $H\ge1$ as in \eqref{gaussmaj}.
By H\"older the sum over $i$ of the absolute values in
\eqref{lattice} is $O((P'_{C_2H}\mu(x))^{1/p_0})$ and the largest
also gains $H^{-\alpha(1-1/\kappa)}$. Since $P'_{C_2H}\mu\ll1$
on $\mathcal G$ and $2/p_0>1$, the sum of squares is at most
\[
          C H^{-\alpha(1-1/\kappa)} P'_{C_2H}\mu(x).
\]
Integrating and summing $j\ge0$ proves \eqref{close} for $\kappa>1$.

\section{Concentration near the boundary}\label{exceptional}
Here $\kappa=1$, so $c=a_*$. Throughout this section we use
\eqref{boundary}. At a resolution $t$, large values of $U_t$
can obstruct \eqref{low}. If a single concentration is near the
boundary, estimating it at each finer resolution may count the
same mass many times. We keep its spatial cutoff fixed while
summing over the finer resolutions.

\subsection{Locating the exceptional regions}
Write $\mathcal B_L$ for the cubes of side $L$ in $\mathcal B$.
For each $P\in\mathcal B_L$ let $\xi_P$ be a function between
zero and one, equal to one on $3P$, vanishing outside $5P$ and
with Lipschitz constant $O(1/L)$. For fixed $x$, put
\[
 b_L(y)=\sup_{\omega,\ P\in\mathcal B_L}\xi_P(x+v_\omega(y)),
 \qquad
 \psi_L(y)=b_L(y)\prod_{L'>L}(1-b_{L'}(y)),\qquad
 \theta_t(y)=\prod_{L\ge t}(1-b_L(y)).
\]
An empty supremum here is zero. All sides in these formulas are
dyadic. The products are finite at each positive lower scale
since $\sum_P|P|\le I$. We have
\begin{equation}\label{partition}
  1=\theta_t+\sum_{L\ge t}\psi_L,\qquad
  |\psi_L(y)-\psi_L(y')|\ll |y-y'|/L
\end{equation}
by summing the Lipschitz constants over the larger sides.

If $\theta_t(y)>0$, then for each $z=x+v_\omega(y)$
\begin{equation}\label{growth}
       \int_{|u-z|\le R}\mu(u)\,du\ll R^d
                          \quad(R\ge t).
\end{equation}
Indeed, cover this ball by the dyadic cubes it meets at a side
between $R$ and $2R$. Any such cube with average greater than
one belongs to a maximal bad cube $P$ of side at least $t$
with $z\in3P$, a contradiction. Boundaries of dilates can be
included by continuity of $\xi_P$. Thus \eqref{gaussmaj}
implies \eqref{low} there. For $x\in\mathcal G$ we have
$\theta_H=1$ throughout the support in \eqref{kernel}, by choosing
$\Lambda$ sufficiently large. This deals with the term $h=0$.
If $\psi_L(y)>0$, some vertex is in $5P$ for a $P\in\mathcal B_L$
and \eqref{growth} holds for \emph{all} vertices with $R\ge2L$,
since $\theta_{2L}(y)>0$.

On the lattice split \eqref{lattice} by \eqref{partition} at
$t=1$, evaluated at $y=w-e(x)$. On the part with $\theta_1>0$
the masses of the unit cells at all vertices are bounded.
In particular $|F(w)|\ll1$ there, since $E$ is finite. We also
have $|F(w)|\ll\sum_\omega\mu(v_\omega(w))$ there, by the
arithmetic--geometric mean inequality for the $m$ factors,
boundedness and $m\ge c$. By \eqref{atomic} the largest absolute
term after summing in $w$ is $O(H^{-\alpha})$. The sum of their
absolute values over $i$ is at most $C P'_{C_3H}\mu(x)$, since
each vertex marginal of the lattice Gaussian majorant in
\eqref{atomic} is bounded by $C H^{-d}$ times a Gaussian of
scale $C_3H$ before extending to cells. This follows by using
the chosen vertex and the increments as coordinates. Multiplying
the two bounds, integrating and summing $j\ge0$ handles this part.

\subsection{Grouping the finer resolutions}
For fixed $j,L,x$ set $R_L=\min(L,H)$ and
\[
       d\sigma_x(w)=dF_x(w)-Z_j(x)\,dw
\]
on $\R^D$, with Lebesgue measure in the second term for both
groups. Thus $Y_t-Z_j=\gamma_t*\sigma_x$. Let $B_i(L)$ be
the sum of
\begin{equation}\label{badterms}
 \int \psi_L(y)a_{i,t}(y)(\gamma_t*\sigma_x)(y)\,dy
         \quad\text{over dyadic }\epsilon\le t\le T=\min(L,H/2),
\end{equation}
together, on the lattice, with \eqref{lattice} multiplied
\emph{inside the sum} by $\psi_L(w-e(x))$. If $T<\epsilon$
the part \eqref{badterms} is empty. We will use the following
bound, where $n=1,2,\ldots$ is an integer and $C_4$ is sufficiently
large:
\[
 A_{L,H,n}(x)=\left(\frac{L}{H}\right)^d
       \#\{P\in\mathcal B_L:\dist(x,P)\le C_4 n H\}.
\]
\begin{lem}\label{cellbound}
There are positive constants $C_5,c_5,c_6$ such that, uniformly in
the list and in the fine truncation, for $x\in\mathcal G$,
\begin{equation}\label{boundcrit}
 \left(\sum_i|B_i(L)|^2\right)^{1/2}
 \ll \min(1,L/H)^{\alpha/2}
       \sum_{\substack{n\ge1\\ n\ge c_5 L/H}}
             n^{C_5}e^{-c_6 n^2} A_{L,H,n}(x)^{1/2}.
\end{equation}
\end{lem}
\begin{proof}
We first describe the cancellation and then count cells. For
each term of \eqref{badterms} write $y=w+z$ with $w$ integrated
against $\sigma_x$ and $z$ against $\gamma_t$. Replace
$\psi_L(w+z)$ by $\psi_L(w)$. The terms with this fixed factor
sum exactly to
\begin{equation}\label{frozen}
 \int\psi_L(w)\big((p_i*\gamma_\epsilon)(w)
                         -(p_i*\gamma_{2T})(w)\big)\,d\sigma_x(w)
\end{equation}
when the range is nonempty, since
$a_{i,t}*\gamma_t=p_i*\gamma_t-p_i*\gamma_{2t}$.
For the error at each $t$ integrate
\begin{equation}\label{move}
 (\psi_L(w+z)-\psi_L(w))
         \big(p_i(w+z)-p_i(w+z+z')\big)
\end{equation}
against $\sigma_x$ and independent $z,z'$ of densities
$\gamma_t,\gamma_{\sqrt3 t}$. Both \eqref{frozen} and the lattice
remainder are also averages of differences of two translates
of $p_i$ with factor $\psi_L(w)$, with the lattice remainder
integrated against $F_x$. The letter $w$ now denotes the point
of the translated measure in $\R^D$ in all three expressions.

For each of these averages, split the standard Gaussian variables
used for the translates according to the least positive integer
$n$ bounding their norms. This part has probability
$O(e^{-c_6 n^2})$, and all the translations have size
$O(nR_L)$, since $2T\le2R_L$ and $R_L\ge1$ in the lattice problem.
In \eqref{move} the factor from $\psi_L$ is $O(nt/L)$ by
\eqref{partition}. In particular its sum over the eligible $t$
is $O(n)$. Every nonzero integrand for a fixed choice of translates
has the following properties:
\begin{enumerate}
\item $|w|\ll nH$, by \eqref{kernel}. Some point $w'$ within
$O(nR_L)$ of $w$ has $\psi_L(w')>0$. Thus for some vertex
$x+v_\omega(w')\in5P$ with $P\in\mathcal B_L$. As
$x\notin\Lambda P$, this requires $L\ll nH$ and
$\dist(x,P)\le C_4 nH$.
\item The sum over $i$ of the absolute differences of the two
translates of $p_i$ is $O(H^{-D})$, again by \eqref{kernel}.
For a single $i$ a nonzero difference requires a vertex
$x+v_\omega(w)$ within $O(nR_L)$ of both $J$ and its complement
in $G$, for one of at most two sets $J$ defining $p_i$.
Indeed a change of membership of a cube requires a change at
one of its vertices. For step functions the cell centres change
the distance bound by at most a fixed constant.
\end{enumerate}

Partition $\R^D$ into cells of side $R_L$. Each cell contributing
to the integral has total variation mass at most
\begin{equation}\label{cellmass}
                 C n^{C_5} R_L^D
\end{equation}
for either measure. Constants denoted by $C_5$ may be increased
a finite number of times. For Lebesgue measure use
$Z_j(x)\le K$. For $F_x$, take one witness $w'$ as in the first
property. All vertex projections of the cell, after adding $x$,
lie in balls of radii $C n R_L$ around the corresponding vertices
of $w'$. Increase $C$ so that these radii are at least $2L$,
which is possible by $L\ll nH$. Their $\mu$-masses are
$O((nR_L)^d)$ by \eqref{growth} at $w'$, including whole unit
cells on the lattice after a fixed enlargement. Apply
\eqref{bases} to $g$ restricted at each vertex to its ball.
The exponent of the radius is $dm/a_*=D$, proving \eqref{cellmass}.

For each eligible $P$ the first property allows at most
$C n^{C_5}(H/R_L)^{dr}$ cells. In fact one may choose the $r$
increment cells in that many ways. One vertex is then constrained
to within $O(nR_L)$ of $P$ and $L\ll nR_L$, leaving only
$O(n^{C_5})$ choices for the origin cell. Thus the sum over $i$
of the absolute integrals for fixed translates is
\begin{equation}\label{badmass}
       \ll n^{C_5} A_{L,H,n}(x)
\end{equation}
apart from the factor $O(nt/L)$ in the moving term.
Here we used $R_L\le L$.

For one fixed $i$, the second property gives at most
\[
        C n^{C_5}(H/R_L)^D (R_L/H)^\alpha
\]
cells in total. To see the saving, fix the increment cells.
The possible origin cells project, by a translation up to an
error $O(R_L)$, into the boundary neighbourhood of thickness
$C n R_L$ of one of the indicated sets. The union of these origin
cells has volume at most $C n^{C_5} H^d(R_L/H)^\alpha$ by
\eqref{boundary}. On the lattice one uses the union of unit cells
at the points of the thickened boundary, increasing the thickness
by $O(R_L)$ to cover rounding. If the thickness exceeds $L(J)$,
the trivial ball of radius $O(nH)$ suffices, since then
$nR_L\gg H$. Divide by $R_L^d$ and count the increment cells.
By \eqref{cellmass}, each absolute integral is therefore
\begin{equation}\label{badone}
            \ll n^{C_5}(R_L/H)^\alpha
\end{equation}
with the same extra factor in the moving term. Take the square
root of the product of \eqref{badmass} and \eqref{badone}.
The triangle inequality in $\ell^2$, the Gaussian probabilities
and the geometric sum of $t/L$ in \eqref{move} give
\eqref{boundcrit}.
\end{proof}

\subsection{Summing the boundary estimate}
Fix the dyadic ratio $v=L/H$. When $n\ge c_5 v$ we have
\[
 \sum_{j\in\mathcal I}\int_{\R^d} A_{vH,H,n}(x)\,dx
   \ll n^d \sum_{P\in\mathcal B}|P|\le n^d I .
\]
Indeed each relevant $P$ has side $vH\ll nH$, appears for only
one $j$, and is counted on a set of volume $O((nH)^d)$.
By Lemma~\ref{cellbound} the contribution of this ratio to the
$L^2(\mathcal G;\ell^2_j)$ norm of the pointwise majorant for the list error is at
most
\[
 C \min(1,v)^{\alpha/2} e^{-c_7 v^2} I^{1/2}.
\]
The bound is summable over dyadic $v>0$. All majorants are
independent of $\epsilon$ and of the choice of lists.
With Section~\ref{sharp} this proves \eqref{close} also at
$\kappa=1$.

\section{Variation on a reversed walk}\label{prob}
For a finite sequence use $V_q$ for the supremum of the $\ell^q$
norm of consecutive changes over all subsequences, and $N_\lambda$
for the corresponding jump count.

\subsection{A stopped estimate}
\begin{lem}\label{mart}
Let $(M_i)_{i=0}^N$ be a nonnegative submartingale in $L^\kappa$,
with $\kappa$ as in \eqref{balanced}. For $\phi,\zeta$ as in
\eqref{def} and \eqref{clip},
\[
  \int V_q(\zeta(M))^q+\sup_{\lambda>0}\lambda^2\int N_\lambda(\zeta(M))
        \ll_{K,q}\int\phi(M_N)\qquad(q>2).
\]
It suffices that the measure be $\sigma$-finite on the initial
$\sigma$-algebra, with the submartingale inequalities understood
on sets of finite measure there.
\end{lem}
\begin{proof}
We can restrict to an increasing exhaustion by sets of finite
measure in the initial $\sigma$-algebra. For bounded stopping
times $S\le T$,
\[
 \int |\zeta(M_T)-\zeta(M_S)|^2
       \ll_K \int\phi(M_T)-\int\phi(M_S).
\]
Apply \eqref{clip}. The integral of the linear term in the
definition of $D_\phi$ is nonnegative by the stopped submartingale
inequality, obtained by summing conditional increments.
The product with $\phi'(M_S)$ is integrable by H\"older when
$\kappa>1$ and by boundedness of the derivative when $\kappa=1$.

Starting from time zero, stop each time $\zeta(M)$ first moves
more than $\lambda/2$ from its value at the preceding stop.
Append the last time and pad by the last time if necessary.
Every change larger than $\lambda$ in a subsequence contains
a stopping step in its half-open interval of times, since before
such a step all values are within $\lambda/2$ of the preceding
stopped value. Disjoint intervals of times require distinct steps.
Summing the displayed inequality proves the jump bound.
Since all values lie in $[0,K]$, summing the jump counts at
thresholds $2^{-l}K$, $l\ge1$, multiplied by $(2^{1-l}K)^q$,
bounds the integral of $V_q^q$ by the same quantity up to a
constant depending on $K,q$. The proof does not require the
clipped process itself to be a submartingale.
\end{proof}

\subsection{The walk and the fixed point}
Fix a finite range $j_0\le j\le j_1$ in $\mathcal I$.
Choose independent increments $R_j$ for $j_0<j\le j_1$
with densities $\nu_{\sqrt3\,2^{j-1}}$. Use Haar measure in
$x\in\R^d$ independently of these choices and set
\[
 X_{j_0}=x,\qquad X_j=x+\sum_{j_0<i\le j}R_i .
\]
With $j$ decreasing, reveal $X_{j_1},\ldots,X_j$.
Conditionally, $X_{j-1}$ has distribution given by $X_j$ plus
an independent increment of the stated density. Indeed we can
substitute $X_j$ for $x$ while holding all the increments fixed.
Haar measure is unchanged and the later positions reveal only
the increments with index greater than $j$. The marginals of
all positions are Haar, and each level of the filtration is
$\sigma$-finite.

By \eqref{oneway}, in decreasing order of $j$, the sequence
$M_j=U_{2^j}(X_j)$ is a nonnegative submartingale. Thus
Lemma~\ref{mart} applies with right side $O(I)$ by
\eqref{gaussmaj}. We next return to the original point.

\begin{lem}\label{remove}
With $C_t=\zeta(U_t)$, uniformly over the finite range,
\[
 \sum_{j=j_0}^{j_1}\int_{\R^d}\E
       |C_{2^j}(X_j)-C_{2^j}(x)|^2\,dx\ll I .
\]
\end{lem}
\begin{proof}
For $j>j_0$ the Gaussian law of $X_j-x$ has density
$\nu_{\sqrt{2^{2j}-2^{2j_0}}}$, dominated by $C\nu_{\sqrt2 s}$
for $s$ as in \eqref{sizes} with $h=0$. Both length parameters
are comparable to $2^j$ with the second larger. Write the latter
law as the difference of two independent variables $u,v$ with
density $\nu_s$. With $t=2^j$, a translation in $x$ gives
\begin{align*}
 \int\E|C_t(X_j)-C_t(x)|^2\,dx
 &\ll \int\E_{u,v}|C_t(x+u)-C_t(x+v)|^2\,dx\\
 &\ll \int\E_u|C_t(x+u)-C_S(x)|^2\,dx .
\end{align*}
Sum by \eqref{sq2} and \eqref{tele}. The initial term is zero.
\end{proof}

A perturbation by $a_j$ costs at most $2(\sum_j |a_j|^q)^{1/q}$
in variation. For jumps of a sum use the sum of counts at half
the threshold and $\lambda^2 N_\lambda(a)\le4\sum_j|a_j|^2$.
The perturbation in Lemma~\ref{remove} has modulus at most $K$,
so its integral of the sum of $q$th powers is also $O_{K,q}(I)$.
Apply these facts on the product measure. The resulting sequence
depends only on $x$. Exhaust $\mathcal I$ by finite ranges,
shift the indices by $b$ and use \eqref{max} to remove the
clipping for $x\in\mathcal G$. We obtain
\begin{equation}\label{dyads}
    \int_{\mathcal G} V_q((Z_j)_j)^q
         +\sup_{\lambda>0}\lambda^2\int_{\mathcal G}
                               N_\lambda((Z_j)_j)\ll I .
\end{equation}

\begin{proof}[Completion of the balanced weak bounds]
Let $x\in\mathcal G$. Consider any chain in $\J(\pi x)$ and group its members by dyadic
size. For the changes within each group use \eqref{close}, with
$\ell^q$ bounded by $\ell^2$. For jumps within the groups at level
$\lambda$, their count is bounded by $\lambda^{-2}$ times the sum
of the squared short variations.

For the changes between groups replace the values by $Z_j(x)$
in each group. The resulting changes are along a subsequence of
the dyadic sequence. Each group contributes at most two endpoints
to the replacements. The $\ell^2$ norm of all replacement errors
is therefore controlled by a constant times
\[
  \left(\sum_j\sup_{J\in\J_j(\pi x)}|W(g;J)-Z_j(x)|^2\right)^{1/2}.
\]

Its squared integral over $\mathcal G$ is $O(I)$ by \eqref{close}.
A jump across groups requires either a jump in the dyadic sequence
above $\lambda/3$ or an endpoint error above $\lambda/3$.
For $D_j$ use the triangle inequality through $Z_j$.
Thus \eqref{dyads}, \eqref{close} and Chebyshev bound by $O(I)$
the measure of the points of $\mathcal G$ where any one of the
three quantities
\[
  \V_q(W),\qquad \lambda N_\lambda(W)^{1/2},\qquad
           \left(\sum_j(\V_{2,j}(W)^2+D_j(W)^2)\right)^{1/2}
\]
evaluated at $\pi x$ exceeds one. Here $W$ denotes
$W(g;\cdot)$ and $\lambda$ is fixed. Add the excluded measure
$O(I)$ and use that these quantities depend only on $\pi x$.
Scaling $g$ by $\tau^{-1/m}$ and changing the jump threshold
accordingly gives the level $\tau$ estimate on $G$ with bound
$C\tau^{-p_0}\|g\|_c^c$. Lemma~\ref{reduction} gives the mixed
weak estimates for $p_\omega=c$.
\end{proof}

\section{Localisation and unequal exponents}\label{sparse}
Our localisation is related to the sparse domination methods
of Lerner \cite[Section 4]{Lerner} and de Fran\c ca Silva and
Zorin-Kranich \cite[Theorem 1.1]{FSZK}. We use a weak bound
with an enlarged distance parameter to control all the large
sets at a stopping time. Grouping a chain by stopping cubes
will allow a square sum.

For Theorems~\ref{main} and \ref{short} choose $p_0>\beta$
as in \eqref{balanced} so close to $\beta$ that $c=mp_0<p_\omega$
for every $\omega$. In Theorem~\ref{weak} take $p_0=\beta$,
$c=a_*$. Use the combined operator
\[
  \mathcal T_\lambda=\sup_{J\in\J(x)}|A_J|
            +\V_q(A)+\lambda N_\lambda(A)^{1/2}
            +\left(\sum_j(\V_{2,j}(A)^2+D_j(A)^2)\right)^{1/2}.
\]
It satisfies the balanced weak estimate from $(L^c)^m$
to $L^{p_0,\infty}$ for each fixed $\lambda$, uniformly in
$\lambda$. Indeed the first term is bounded, by \eqref{volume}
and \eqref{bases}, by a constant times
$\prod_\omega(\mathcal M |f_\omega|^c)^{1/c}$ on $G$. Use weak
type $(1,1)$ and weak H\"older. The same balanced bound holds
with $B$ replaced by $B+3$ in all definitions.

Use dyadic cubes in $G$ of side $2^j$ with $j\in\mathcal I$,
half-open with integer points taken on the lattice. For such a cube
$Q$ with side $\ell(Q)$ let $Q^*$ be its enlargement by distance
$4B\ell(Q)$ in the maximum norm, intersected with $G$. Put
\[
 b_Q=\prod_{\omega}\left(\frac1{|Q^*|}
                     \int_{Q^*}|f_\omega|^c\right)^{1/c}.
\]
Call a family $\mathcal S$ sparse if there exist disjoint measurable
$E_Q\subset Q$, $Q\in\mathcal S$, with $|E_Q|\ge |Q|/2$.

\begin{prop}\label{sp}
For each $\lambda>0$ and each truncation to $j_-\le j\le j_+$
in $\mathcal I$, there is a sparse family such that the truncated
operator satisfies, almost everywhere,
\begin{equation}\label{sp-e}
             \mathcal T_\lambda(x)
               \ll \left(\sum_{Q\in\mathcal S}
                              b_Q^2\ind_Q(x)\right)^{1/2}.
\end{equation}
The constant is uniform in the truncation and the threshold.
\end{prop}
\begin{proof}
Tile $G$ by dyadic cubes of side $2^{j_+}$. A cube $Q$ in the
recursion is responsible for a consecutive block of remaining
sizes starting at $2^{j_-}$. Its largest size is $\ell(Q)$ for
an initial cube and $\ell(Q)/2$ thereafter. Thus $L(J)<2\ell(Q)$.
All such sets admissible at
$x\in Q$ are contained in $Q^*$, by \eqref{sets}. Apply the
balanced weak bound with parameter $B+3$ to the inputs restricted to
$Q^*$. The bad set in $Q$ on which this operator exceeds $K b_Q$
has measure at most $|Q|/4$, for a sufficiently large fixed $K$
since $c=mp_0$ and $|Q^*|\ll |Q|$. When $b_Q=0$ the local operator
vanishes, and recursion there is unnecessary.

Take maximal proper dyadic subcubes $P\subset Q$ on which the bad
set occupies more than half the measure. They have total measure
at most $|Q|/2$ and cover almost all of the bad set, by dyadic
differentiation or the singleton scale on the lattice. Outside
them all remaining sizes are controlled at $x$ by $K b_Q$.
For $x\in P$ take a good point $y$ in the dyadic parent of $P$
inside $Q$. Then $|x-y|\le2\ell(P)$. Every set admissible at $x$
in the remaining sizes with $2^j\ge\ell(P)$ is allowed at $y$
with parameter $B+3$. Its value for the restricted inputs is
exactly its original value. Thus the whole block of these sizes
has operator at most $K b_Q$. For the smaller sizes, recurse in
$P$ with upper dyadic size $\ell(P)/2$. Stop when no sizes remain.
The selected cubes are sparse by the measure estimate.

For a fixed $x$, the successive blocks partition the dyadic
indices. Within each block the short squares sum to at most
$K^2 b_Q^2$, and the same bound holds for $\lambda^2$ times the
number of internal jumps in any one chain. Internal $q$-variations
combine in $\ell^q$, bounded by $\ell^2$. A chain has at most
two endpoints per block for changes between blocks. Their
absolute values are at most $K b_Q$ for the block containing
them. The sum of squares of such changes is therefore bounded
by a constant times $\sum_{Q\ni x}K^2 b_Q^2$. This handles both
their $q$-variation and the additional jumps, and proves
\eqref{sp-e}.
\end{proof}

\begin{proof}[Completion of the upper bounds]
Write $P=\prod_\omega(\mathcal M |f_\omega|^c)^{1/c}$, using
the uncentred maximal operator over axis-parallel cubes.
For $x\in Q$, $b_Q\ll P(x)$, since $Q^*$ is contained in a
cube of comparable size. By H\"older and the maximal inequality,
$\|P\|_p\ll\prod_\omega\|f_\omega\|_{p_\omega}$.
If $p\le2$, subadditivity at $p/2$ bounds the $p$th power
of the norm on the right of \eqref{sp-e} by
\[
        \sum_Q b_Q^p|Q|\le2\sum_Q b_Q^p|E_Q|\ll\int P^p.
\]
If $p>2$, test the square of the right side against a nonnegative
$u$ of norm one in the dual of $L^{p/2}$. The integral is at most
a constant times $\sum_Q\int_{E_Q}P^2\mathcal M u\ll\|P\|_p^2$
by the same inequalities. This proves the strong assertions.

When $c=a_*$ and $p_\omega\ge c$, weak H\"older gives instead
$\|P\|_{p,\infty}\ll\prod_\omega\|f_\omega\|_{p_\omega}$
by the maximal inequality, including its weak endpoint.
For clarity, weak H\"older follows by normalising each factor
to weak norm one and taking a union bound at levels
$\tau^{p/p_\omega}$, with bounded factors estimated directly.
Outside $\{P>\tau\}$ only cubes with $b_Q\le C\tau$ can
contribute to \eqref{sp-e}. For these cubes the preceding
duality proof with any $s>\max(2,p)$ bounds
\[
 \left\|\left(\sum_{b_Q\le C\tau} b_Q^2\ind_Q\right)^{1/2}
                                              \right\|_s^s
       \ll \|\min(P,\tau)\|_s^s
       \ll \tau^{s-p}\|P\|_{p,\infty}^p .
\]
Chebyshev at height $\tau$ proves the weak assertion, adding
back $\{P>\tau\}$.

Take increasing truncations in all estimates. The short and
jump bounds follow with $q=3$ in this argument independently
of any other desired variation exponent.
\end{proof}

\section{A bound from one short length}\label{tails}
We return to the lattice. The preceding proof used a weak
estimate and localised it. For Theorem~\ref{tail} we work in
$L^2$ throughout and keep the initial terms in each telescoping
sum. We first give the untruncated version of the martingale
argument.

\begin{lem}\label{mart2}
For a finite nonnegative $L^2$ submartingale $(M_i)_{i=0}^N$
and $q>2$,
\[
 \|\max_i M_i\|_2+\|V_q(M)\|_2+
       \sup_{\lambda>0}\lambda\|\sqrt{N_\lambda(M)}\|_2
          \ll_q\|M_N\|_2 .
\]
\end{lem}
\begin{proof}
As in Lemma~\ref{mart} we may work on a probability space.
For bounded stopping times $S\le T$ and an event $E$ at $S$,
\[
  \int_E|M_T-M_S|^2\le \int_E M_T^2-\int_E M_S^2 .
\]
Use the nonnegativity of $\int_E M_S(M_T-M_S)$.
The greedy stops of Lemma~\ref{mart} applied directly to $M$
give the jump bound. For variation the upper limit on the
size of a jump can now depend on the path.

Let $M^*=\max_i M_i$. Then
$\|M^*\|_2\le2\|M_N\|_2$ by Doob's inequality. Indeed the first
passage of $u$ gives
$u\,\mu\{M^*>u\}\le\int_{\{M^*>u\}}M_N$. Integrate against $2\,du$
and apply Cauchy--Schwarz. The finite maximum is in $L^2$.
For $k\in\Z$ let $T_k$ be the first time $M_i>2^k$, with value
$N+1$ if absent. Consider the times
\[
 I_k=[T_k,T_{k+1})\cap[0,N],\quad
 E_k=\{T_k<T_{k+1}\},\quad U_k=2^{k+1}.
\]
An empty time interval contributes zero. The event $E_k$ is
known when $T_k$ is reached. Starting at $T_k$ on this event
and stopping by $T_{k+1}\wedge N$, the preceding proof bounds
the integral of the number of jumps in $I_k$ by
\[
    4\lambda^{-2}\int_{E_k}M_{T_{k+1}\wedge N}^2 .
\]
The right endpoint, even if it gives an overshoot, is included
in the bound. Formally one may start at $T_k\wedge N$ and
restrict to $E_k$, which is measurable then.
All values within $I_k$ lie between zero and $U_k$.
Summing the jump counts at thresholds $2^{-l} U_k$, $l\ge1$,
multiplied by $(2^{1-l}U_k)^q$, gives
\[
 \int V_q(M|_{I_k})^q\ll_q
   U_k^{q-2}\int_{E_k}M_{T_{k+1}\wedge N}^2 .
\]
For $v\ge0$, $v^2\le U_k^2+U_k^{2-q}v^q$.
It follows that
\[
 \sum_k\int V_q(M|_{I_k})^2
  \ll_q\int\sum_{k:E_k}\big(U_k^2+M_{T_{k+1}\wedge N}^2\big)
  \ll_q\int(M^*)^2 .
\]
The last sum is bounded pointwise. The $U_k$ grow geometrically
up to $2M^*$. Every actual exit from a nonempty interval is the
entry into the next nonempty interval, so its value is bounded by
the $U$ of that next level. There is at most one final value.
In any subsequence the changes between levels use at most two
endpoints from each nonempty level, and the initial run of zeros
costs nothing. Their sum of squares is at most $C(M^*)^2$.
Combining with the within-level bound using $q>2$ completes
the proof.
\end{proof}

\subsection{Keeping the first terms of the squared losses}
Let $H=2^J$ with $J\ge0$. Use the construction of
Section~\ref{gaussian} for $g\in L^{2m}(\Z^d\times E)$ with no
normalisation. It also applies without labels. Put
\[
  E_t(g)=\int_{\R^d} W_t(x)^2\,dx,\qquad
  \mathcal B_H(g)=H^{-\alpha/2}\|g\|_{2m}^m+
    \sum_{h\ge0}2^{-\alpha h/2}
       \left(\sum_{\ell=\max(0,J-h)}^{\max(J,h)+b-1}
                           E_{2^\ell}(g)\right)^{1/2}.
\]
In this section the symbol $\mathcal B_H$ denotes this numerical
bound. We have $E_t(g)\ll\|g\|_{2m}^{2m}$ for $t\ge1$ by
\eqref{gaussmaj}, whose proof by Jensen works also for
$p_0=2$, $c=2m$. In particular the displayed series converges.

\begin{lem}\label{taildiag}
For the diagonal averages \eqref{tagged},
\[
  \sup_{\lambda>0}
      \|\mathcal L_{\lambda,[H,\infty)}(W(g;\cdot))\|_2
                                   \ll \mathcal B_H(g).
\]
\end{lem}
\begin{proof}
Here the symbol on the left means the same combined operator
as for $A_J$. By \eqref{gcs}, the arithmetic--geometric mean
inequality and \eqref{compose}, for all $x$,
\begin{align}
 0\le W_S(x)&\le P_s' W_t(x), \notag\\
 \E_s |Y_t(x,\cdot)-W_S(x)|^2
       &\le P_s' W_t^2(x)-W_S(x)^2,\label{sq-tail}\\
 P_s'\big(|W_t-W_S(x)|^2\big)(x)
       &\le P_s' W_t^2(x)-W_S(x)^2 .\notag
\end{align}
Indeed $\E_s Y_t=W_S$, while $\E_s |Y_t|^2\le P_s' W_t^2$.
For the last line expand the square and use the first line.
Use the sizes of \eqref{sizes} for $j\ge\max(J,h)$.
The integral of the right side is $E_{2^{j-h}}(g)-E_{2^{j+b}}(g)$.
Its sum in $j$ is bounded by the sum in $\ell$ in $\mathcal B_H$.

In the expansion \eqref{rest} use Cauchy--Schwarz in each
coefficient and sum over the list. By \eqref{dom} and
\eqref{small} the sum of squares is bounded by the right side
of \eqref{sq-tail} times $C 2^{-\alpha h}$. This includes the
initial term using $p_i$ when $h=0$. After integration over
\emph{all} $x$ and summation in $j$, the triangle inequality in
$h$ gives the series in $\mathcal B_H$. The analogous estimate
for \eqref{lattice} uses \eqref{atomic} to bound the sum of
squares at size $2^j$ by
\[
  C 2^{-\alpha j} 2^{-jD}
      \sum_w \exp(-c_2|w-e(x)|^2/2^{2j}) |F(w)|^2 .
\]
The integral in $x$ is $O(2^{-\alpha j}\|g\|_{2m}^{2m})$ by
Jensen in the labels, the arithmetic--geometric mean inequality
at the vertices and the lattice Gaussian marginal bound.
This proves \eqref{close} on all of $\R^d$ for $j\ge J$ with
right side $C\mathcal B_H(g)^2$.

For the longer changes use the walk of Section~\ref{prob}
starting at $j_0=J$. In decreasing order of $j$, the untruncated
values $W_{2^j}(X_j)$ form a nonnegative submartingale by the
first inequality above, with terminal norm $E_H(g)^{1/2}$.
Apply Lemma~\ref{mart2}. The proof of Lemma~\ref{remove} applies
without clipping by the last inequality in \eqref{sq-tail}
at $h=0$. An $\ell^2$ perturbation controls variation, jumps
and the maximum as in Section~\ref{prob}. The same grouping of
the sharp averages by size proves the claim, using $Z_j$ for
the maximum as well.
\end{proof}

\subsection{Different functions}
For $f_\omega$ on $\Z^d$ with no labels we deduce
\begin{equation}\label{polar-tail}
    \sup_{\lambda>0}\|\mathcal L_{\lambda,[H,\infty)}(A)\|_2
           \ll\prod_\omega \mathcal B_H(f_\omega)^{1/m}.
\end{equation}
Indeed, divide each $f_\omega$ by
$(\mathcal B_H(f_\omega)+\varepsilon)^{1/m}$.
For the resulting inputs $\mathcal B_H(f_\omega)\le1$.
At each $x,t$, the $m$th root of $W_t$ is subadditive in the
input by expansion and Gowers--Cauchy--Schwarz. For one function
supported on a single label, its $W_t$ is the unlabelled moment
times $|E|^{-(r+1)}$, since all labels must coincide. Conjugation
leaves this moment unchanged. Thus for $g_z$ in the proof of
Lemma~\ref{reduction},
\[
    E_t(g_z)\ll_r \sum_\omega E_t(f_\omega),
       \qquad \mathcal B_H(g_z)\ll_r\sum_\omega\mathcal B_H(f_\omega).
\]
Apply Lemma~\ref{taildiag} and \eqref{extract}. The jump threshold
rescales with the product of the normalisations. Restore the
inputs and let $\varepsilon\downarrow0$.

\subsection{Replacing Gaussian data by a single length}
Let $Q_T=\{0,\ldots,T-1\}^d$. For unlabelled $f$ and $t\ge1$
we claim
\begin{equation}\label{onet}
 E_t(f)^{1/2}\ll\|V_T(f;\cdot)\|_2+
                    \min(1,T/t)\|f\|_{2m}^m .
\end{equation}
For $t<T$ use the trivial bound for $E_t$. Otherwise add an
independent uniform cube $z\in\Pp(Q_T)$ to the parameter $w$ in
the formula for $W_t(x)$. The weight change, after translation
of the lattice summation, is bounded by
\[
 |\gamma_t(y-z)-\gamma_t(y)|
       \ll (T/t)t^{-D}\exp(-c_8 |y|^2/t^2),
\]
by differentiation since $|z|\ll T\le t$. Its cost in $L^2_x$
is $O((T/t)\|f\|_{2m}^m)$ by Cauchy--Schwarz, using the bounded
mass of this Gaussian majorant without $T/t$ and the marginal
estimate as for \eqref{lattice}.

In the resulting product averaged over $z$, Gowers--Cauchy--Schwarz
on the small cube bounds the modulus by
$\prod_\omega V_T(f;v_\omega(w))^{1/m}$. Bound this by the
arithmetic mean. For each vertex, the resulting operator on
$V_T$ has a kernel bounded by $C t^{-d}\exp(-c_9|u-x|^2/t^2)$
from lattice $u$ to real $x$. This follows by using the vertex
and all the increments as coordinates. Both marginal masses are
bounded, so the operator has bounded $L^2$ norm. This proves
\eqref{onet}.

\begin{proof}[Proof of Theorem~\ref{tail}]
For dyadic $H$ insert \eqref{onet} into $\mathcal B_H$.
The first term on the right of \eqref{onet} costs only a constant,
since $\sum_h 2^{-\alpha h/2}\sqrt{b+h}<\infty$.
For the second, put $u=\log_2(H/T)$. Before the factor
$2^{-\alpha h/2}$, the square root of the sum of the squared
minima is $O(2^{h-u})$ if $h\le u$, by geometric summation.
If $h>u$ it is $O(\sqrt{1+h-u})$, counting the terms with
$2^\ell<T$ and summing the rest geometrically.
After weighting and summing, both bounds cost
$O(2^{-\alpha u/2})$, since $0<\alpha\le1$. This proves
\eqref{tail-e} by \eqref{polar-tail}. For general $H$ round down
to a power of two. If $T$ exceeds the rounded value, use
$\mathcal B_{2^{\lfloor\log_2 H\rfloor}}(f)\ll\|f\|_{2m}^m$
and $T/H>1/2$.
\end{proof}

\section{Sign sequences and the distribution of variation}\label{law}
We now use the more precise estimate \eqref{polar-tail}. It
keeps one energy for each scale, which is useful when the
information available is asymptotic at every fixed length.

\begin{lem}\label{two}
Assume \eqref{signs}. For $R\ge1$ fixed let
$f_X(n)=a(n)\ind_{[1,RX]}(n)$ on $\Z$. Then for each $t\ge1$,
\begin{equation}\label{fixedt}
     \limsup_{X\to\infty} X^{-1} E_t(f_X)\ll_{r,R}t^{-2}.
\end{equation}
\end{lem}
\begin{proof}
Write the real centre as $n+\theta$ with $n\in\Z$ and
$0\le\theta<1$. In $W_t^2$ take two parameter vectors
$w,w'\in\Z^{r+1}$ relative to $n$. The weight is
\[
  \gamma_t(w-e(\theta))\gamma_t(w'-e(\theta)).
\]
For fixed $w,w'$ the product of signs involves $2m$ shifts of $n$.
The support conditions simply put $n$ in a translated interval
differing from $[1,RX]$ by $O_{w,w'}(1)$ integers.
Remove shifts of even multiplicity. If any remain, they
are distinct, even in number and at most $2m$. Translate the
shifts to be nonnegative and apply \eqref{signs}. The normalised
sum over $n$ tends to zero in this case. It is always bounded
by $R+1$, so for fixed $t$ we may take the limit under the two
Gaussian sums and the integral over $\theta$.

For all multiplicities to be even, two linearly independent
equalities between vertices are necessary. If there are no
equalities across the two cubes, there is an equality within
each one. A cross equality and an internal equality are independent
by their coefficients on the two origins. In the remaining case
every vertex is paired across the cubes. There are at least two
different pairs and the two rows have origin coefficients
$(1,-1)$ but different increment coefficients, so are independent.

There are boundedly many choices of these two equations. Fixing
all coordinates except two corresponding to a nonzero minor
leaves at most one possible pair of integer values. The Gaussian
weight is at most
$C t^{-2(r+1)}\exp(-c_{10}(|w|^2+|w'|^2)/t^2)$
uniformly in $\theta$. Sum in the remaining $2(r+1)-2$
coordinates to obtain \eqref{fixedt}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{signapp}]
Take $H=2^J$ first. Restrict all inputs to $[-RX,RX]$, for a
fixed $R$ large enough depending on $B,C$. All sets in the
theorem are contained there. For each free input
$\mathcal B_H(f_\omega)\ll X^{1/2}$ uniformly. The same trivial
bound applies to prescribed inputs and follows from
$E_t(f_\omega)\ll X$ for all $t\ge1$. Thus after normalisation
by $X^{1/2}$ we have a summable majorant for the series defining
$\mathcal B_H$. Apply Lemma~\ref{two} at each fixed $2^\ell$.
For a prescribed input this gives
\[
 \limsup_{X\to\infty}X^{-1/2}\mathcal B_H(f_X)
    \ll H^{-\alpha/2}+
        \sum_{h\ge0} 2^{-\alpha h/2}2^{-\max(0,J-h)}
    \ll H^{-\alpha/2}.
\]
Each prescribed vertex therefore saves a factor
$H^{-\alpha/(2m)}$ in \eqref{polar-tail}. Squaring proves
\eqref{sign-e}. Round general $H$ down to a power of two.
\end{proof}

The tail estimate allows one to pass from finite words to a
statistic involving entire chains. In the next statement
$\mathcal V_q(a)$ means the variation of $V(a;J)$.

\begin{cor}\label{lawcor}
Let $C\ge1$ and $2<q<\infty$.
Suppose \eqref{signs} holds at every even order. Take $x$ uniformly
in $\{1,\ldots,X\}$ and use all sets allowed by \eqref{sets}
with $L(J)\le CX$. Then $\mathcal V_q(a)(x)$ converges in
distribution and in every finite positive moment to the
variation at zero of independent uniform signs on $\Z$ with
the same $B,\alpha$ and no upper length cutoff.
One may impose a fixed lower bound on $L(J)$, restrict to
intervals, or do both.
\end{cor}
\begin{proof}
For a fixed upper length cutoff the statistic sees a finite word.
It is invariant under reversing all signs, since $m$ is even.
Every function of such a word invariant under global negation is
a linear combination of even products of the coordinates, by
expansion in the characters of the discrete cube. Thus the
truncated statistic has the claimed limiting law and second
moment by \eqref{signs}, ignoring a bounded number of starting
points at the lower end. This also applies to the square of a
difference of two fixed truncations.

Write $V^{\le L}$ for the truncated variation and
$M^{[H,L]},V^{[H,L]}$ for the maximum and variation on the
indicated range. Choose a fixed integer $K_0>4B+4$.
For $L\ge K_0H$ we have pointwise
\[
 0\le V^{\le L}-V^{\le K_0H}
      \le 2 M^{[H,L]}+V^{[H,L]}.
\]
Indeed retain the part of a chain with lengths below $H$.
Append an interval of length $K_0H$ containing $x$ and all
the retained sets, which exist within distance $2BH$ of $x$.
This interval is admissible and also works when the family is
restricted to intervals. If a fixed lower bound on lengths is
imposed, take $H$ larger than that bound.
For the crossing increment the
replacement costs at most $2M^{[H,L]}$, and the subsequent
increments cost at most $V^{[H,L]}$. Chains entirely in one
part satisfy the same bound.

For $L=CX$ the limsup of the mean square of the difference
is $O(H^{-\alpha})$ by \eqref{sign-e}. The same bound holds
for any fixed larger truncation in the limiting sign model,
by the finite word observation and monotonicity. Let this larger
truncation tend to infinity. Monotone convergence gives the
bound for the full variation in that model, including its
square integrability. Now let $H\to\infty$ after comparing
bounded Lipschitz tests at cutoff $K_0H$. This proves convergence
in distribution. Theorem~\ref{main} with $p_\omega=mp$ and
inputs cut off at $[-RX,RX]$ gives a bound uniform in $X$
on every moment of order $p\ge2$ under the uniform law of $x$.
For each desired moment take a strictly larger such $p$ and
use uniform integrability.
\end{proof}

The same proof works jointly for the maximum and the variation.
For intervals it also applies after subtraction from $V(a;J)$
of a deterministic function of $|J|$ decreasing to zero from
some length onwards. Indeed its maximum and variation on the
tail are bounded by its value at the first allowed length there.

\subsect{Products along affine forms}
As an example, assume the ordinary Liouville correlation
statement of \cite[Theorem 1]{VV} for all fixed orders and
constant weight. Then Theorem~\ref{signapp} and
Corollary~\ref{lawcor} apply to either sequence
\[
 a(n)=\lambda(n)\lambda(n+1),\qquad
 a(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2).
\]
In fact take any nonempty finite product of Liouville values
at positive integer affine forms $u_i n+v_i$, with $u_i>0$,
$v_i\ge0$ and all $v_i/u_i$ distinct. In an expansion of a
nonempty shifted product, proportional forms occur at equal
offsets $h+v_i/u_i$. On factoring out the content of each
form, complete multiplicativity leaves a constant sign and
primitive forms which cancel in pairs at equal offsets. The
smallest offset occurs exactly once. Apply the assumed statement
to the nonempty list of remaining pairwise nonproportional forms.
This verifies the hypothesis on the signs.

\section{Two failures at the endpoints}\label{end}

\subsection{The one-dimensional boundary at exponent one}
For $d=\alpha=1$, \eqref{sets} implies
$|J\triangle (J+u)|\le B|u|$. On the lattice, $u=1$ shows
that $J$ is a union of at most $B/2$ integer intervals.
On the line convolve $\ind_J$ with a nonnegative smooth compactly
supported approximate identity of mass one. Each resulting
smooth function has derivative of $L^1$ norm at most $B$, by
the difference quotient bound and Fatou's lemma. Hence for any
increasing list of Lebesgue points the sum of the absolute changes
of $\ind_J$ along the list is at most $B$, by taking limits.
On this full-measure set the binary values can therefore switch
only a bounded number of times. As $J$ is bounded, it agrees almost
everywhere with a union of at most $B/2$ intervals.

Replace each real set by its points of density one. This choice
respects inclusion, preserves all the averages by \eqref{bases}
and yields a union of intervals with the same bound on their
number. The diameter does not increase. The distance from $x$
may increase by at most the old diameter. Thus \eqref{boundary}
holds in either group with a constant depending on $B$, upon
allowing $2B$ in \eqref{sets}. Apply the weak estimates already
proved.

\subsection{Many holes with a small translation cost}
We prove the negative assertions of Theorem~\ref{weak}.
Fix $d>\alpha$ and let $P$ tend to infinity through powers of two.
Use sides
\[
      H_i=3P K_0^i,\qquad 0\le i\le n,
\]
where $K_0$ is a sufficiently large fixed power of two and $n$
is maximal with $H_n\le P^{d/\alpha}$. Thus $n\to\infty$.
Intersect all boxes with $G$. Set
\[
 I=[0,2H_n)^d,\quad
 E_P=\bigcup_{z\in\Z^d}(Pz+[0,1)^d),\qquad
 f=P^{d/a_*}\ind_{I\cap E_P}.
\]
Thus $E_P=P\Z^d$ on the lattice and
$\|f\|_{a_*}^m=|I|^{1/\beta}$ in both settings.

At each point $x\in[0,H_n)^d$, take the corner
$x'=P\lfloor x/P\rfloor$ coordinatewise, the full boxes
$Q_i=x'+[0,H_i)^d$ and, for $i\ge1$, the punctured boxes
\[
      R_i=Q_i\setminus\big((Q_i\setminus Q_{i-1})\cap E_P\big).
\]
We have $x\in Q_0$ and $Q_{i-1}\subset R_i\subset Q_i$.
The number of holes is at most $H_i^d P^{-d}$, and
$P^{-d}\le H_i^{-\alpha}$. For $1\le |u|\le H_i$ the translation
cost of $R_i$ is at most
\[
   2d |u| H_i^{d-1}+2 H_i^d P^{-d}
            \le (2d+2)H_i^d (|u|/H_i)^\alpha .
\]
For $0<|u|<1$ in the Euclidean case, the cost of the holes
is at most $2d|u| H_i^d P^{-d}$, by summing the costs of the
unit boxes. Together with the cost of translating $Q_i$ this
gives at most $4d H_i^d(|u|/H_i)^\alpha$.
As $|R_i|\ge H_i^d/2$ this gives \eqref{sets} with $B=8d$.
Larger shifts and the diameter and distance conditions are
immediate. For large $P$ the two sizes $L(Q_i),L(R_i)$ lie in
the same dyadic range, since $H_i$ is $3/2$ times a power of
two and $L(R_i)/H_i\to1$ uniformly.

We have $V(f;Q_i)\gg1$. Take all integer cubes with vertices
in $[0,H_i/P)^d$, scale them by $P$ and add $x'$ to the origin.
Add independently a cube over $G$ with vertices in $[0,1)^d$.
These choices give disjoint copies of a fixed positive volume
in parameter space, since the coarse and fine parts of each
vertex can be recovered. The weight is $P^D$ and the number of
coarse cubes is comparable to $(H_i/P)^D$ by \eqref{volume}.
In $R_i$ all contributing vertices are in $Q_{i-1}$. Thus
\eqref{bases} bounds the numerator by
$\|f\ind_{Q_{i-1}}\|_{a_*}^m=H_{i-1}^D$, so
$V(f;R_i)\ll K_0^{-D}$ by \eqref{volume}.
Choose $K_0$ so that every change from $R_i$ to $Q_i$ exceeds
a fixed positive $\lambda$. On a set of size $2^{-d}|I|$ the one
chain has at least $n$ such jumps, including one in each of $n$
distinct dyadic ranges. This contradicts each stated weak estimate
as $n\to\infty$.

\subsection{Variation exponent two}
We finish the proof of Theorem~\ref{main}. The source of the
example is the large square variation of partial sums of independent
signs. A precise asymptotic is known from work of A.~Lewko and
M.~Lewko \cite[Theorem 1]{LL}. We include a weaker elementary
argument and explain the two steps that transfer the failure to
the Gowers moment at each rank.

\subsect{A bounded martingale}
Let $S_i$ be the simple symmetric random walk starting at zero
with $N$ steps, and fix $A>1$. With probability tending to one
as $N\to\infty$ there are at least $N/4$ indices $0\le i<N/2$
such that
\begin{equation}\label{walkgood}
 |S_{i+k}-S_i|\ge A\sqrt k
      \qquad\text{for some }1\le k\le N/2.
\end{equation}
Indeed, for each fixed start try $k=2^l$. If two successive
trials at $2^{l-1},2^l$ both fail, the increment on the second
half has modulus at most $2A\sqrt{2^l}$. These second halves
are disjoint over $l$, and for all large enough $l$ their
increments have probability bounded below in terms of $A$ of
exceeding that threshold, by the central limit theorem. Thus the
probability of no success tends to zero uniformly in $i$.
The expected number of failed starts is $o(N)$.

Put $M_i=S_{i\wedge T}/\lceil 4\sqrt N\rceil$ where $T$ is the
first time $|S_i|\ge 4\sqrt N$ or $N$ if none. This is a
martingale bounded by one. The probability of reaching the
threshold is at most $1/16$, by stopping the submartingale $S_i^2$.
On a set of probability bounded below, there is no such stop and
at least $N/4$ starts satisfy \eqref{walkgood}. Associate an
interval of times $[i,i+k]$ to each good start and select disjoint
intervals greedily from longest to shortest. The threefold
enlargements cover all good starts. The sum of the lengths of
the selected intervals is $\gg N$, since a tripled interval of
length $3k$ covers at most $4k$ integer times.
A subsequence containing all their endpoints gives
\begin{equation}\label{walkvar}
  \mathbb P\big\{ V_2(M)\ge c_0 A\big\}\ge c_0
\end{equation}
for an absolute $c_0>0$ and sufficiently large $N$ depending on $A$.

\subsect{Weighted dyadic averages}
Use the uniform integers in $I=[0,2^{P(N+1)})$ with $P$ a
positive integer to be chosen. Read the digits of the integer
from most to least significant, padding with initial zeros.
Use the bits in positions $Pi+1$ for $1\le i\le N$ as the
steps of the walk, and let $f$ be its bounded terminal value
$M_N$ on $I$, zero elsewhere.

Take $J_0(x)=I$ and $J_i(x)$ to be the dyadic cell containing
$x$ defined by the first $Pi+1$ bits for $1\le i\le N$. The
ordinary average of $f$ there is $M_i(x)$ by conditioning.
Let $\rho_J$ be the marginal law of the origin of a uniform cube
in $\Pp(J)$, which is also the marginal at each other vertex.
We claim that
\begin{equation}\label{digit}
 |\rho_{J_i(x)}f-M_i(x)|\ll_r 2^{-P}
 \qquad(0\le i\le N)
\end{equation}
where $\rho_J f$ denotes the weighted average.
For any integer shift $t$ one has
$\|\rho_J-\tau_t\rho_J\|_1\ll_r |t|/|J|$.
To see this translate the whole cube by $t$ in its origin
coordinate and count the vertices near the two ends by
\eqref{volume} and its marginal bound. On $J_i(x)$ the values
of $f$ repeat in periods dividing the cell length, of length
at most $2^{1-P}|J_i(x)|$ for $i<N$. Indeed the bits before the
next step are free and unused. Extend this pattern periodically
outside the cell, leaving the original weighted average unchanged.
Average its translates over a period and use the translation
bound on $\rho_J$. This proves \eqref{digit}, with equality of
the means at $i=N$.
Choose $P$ large after $N$. The error sequence has variation at
most $C_r\sqrt{N+1}\,2^{-P}$ and the order of the decreasing
chain can be reversed. By \eqref{walkvar},
\begin{equation}\label{weightedbad}
 \left|\left\{x\in I:
      V_2\big((\rho_{J_i(x)} f)_{0\le i\le N}\big)\ge c_r A
                  \right\}\right|\gg_r |I|
\end{equation}

\subsect{A derivative of the cube moment}
For $-1\le t\le1$ let $g_t=(1+t f)\ind_I/2$. For every
dyadic cell $J\subset I$, $V(g_t;J)$ is a polynomial of degree
at most $m$ in $t$, and
\[
  \left.\frac{d}{dt}V(g_t;J)\right|_{t=0}=m\,2^{-m}\rho_J f .
\]
This uses the common vertex marginal. By polynomial interpolation
at $m+1$ fixed distinct points of $[-1,1]$ the derivative is a
fixed linear combination of the moments at these points. Each
$g_t$ takes values in $[0,1]$ and
$\prod_\omega\|g_t\|_{p_\omega}\le |I|^{1/p}$.
By \eqref{weightedbad} and the triangle inequality for $V_2$,
at least one of the $m+1$ functions gives variation at least
$c'_r A$ on a set of size $\gg_r |I|$, by the pigeonhole principle.
Since $A$ is arbitrary this rules out even a weak $L^p$ bound.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) was used for mathematical exploration,
the formulation and writing of the proofs, source comparisons,
internal review and preparation of the files. The inequalities
are proved in the text. Lean checks cover selected scalar
identities at $\kappa=1$ and a finite telescoping inequality.
Finite enumerations check small instances of the counts.
Neither is used as a premise. No formalisation of the full
theorems or independent human review is claimed.

\end{document}